\documentclass[11pt]{amsart}
\input{glyphtounicode}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact Rational Certificates for the Equilibrium Payoff Set of
the Trinity-Infinity Series II Game G3: A Generator--Checker Pipeline},pdfauthor={Takuya Nemoto},pdfsubject={CC BY 4.0}}
\theoremstyle{remark}

\providecommand{\doi}[1]{DOI \href{https://doi.org/#1}{\nolinkurl{#1}}}

\title[Exact rational certificates for the equilibrium set of $G_3$]{Exact Rational Certificates for the Equilibrium Payoff Set of
the Trinity-Infinity Series~II Game $G_3$: A Generator--Checker Pipeline}
\author{Takuya Nemoto}
\urladdr{https://orcid.org/0009-0000-1406-0547}
\date{22 December 2026}

\begin{document}

\begin{abstract}
The nine-point equality $E(\delta) = P_{23}(\delta)$ of Theorem R8(2) for
the three-player game $G_3$ of the Trinity-Infinity Series II paper was
proved by a computer-assisted argument whose dual vectors were produced
and checked inside a single script, were never written to files, and
therefore could not be re-verified by a third party. This paper repackages
that computational part as \emph{certificates}: for each of the nine rational
values of $\delta$, a single JSON file containing the facet data of
$P_{23}(\delta)$ and, for every unknown facet and every action profile, a
dual vector certifying the required bound in exact rational arithmetic.
An independent checker --- a separate implementation that recomputes the
points and facets from $\delta$ and accepts only the multipliers from the
certificate files --- verifies all nine certificates: at each point there
are 23 points, 24 facets (12 known, 12 unknown) and 96 cases, every case
carries a dual vector, there are no Farkas cases, and the largest weight
placed on an unknown facet is exactly $1$, so the contraction closes with
factor $\delta < 1$. Deliberately corrupted certificates are all rejected:
twelve mutation variants per point, $12 \times 9$ in total, are caught,
and the checks run in continuous integration. What is new here is only
the certificate form: a certificate for the three-player game $G_3$ that a
third party can verify using rational arithmetic alone. Duality-based
characterisation of equilibrium payoff sets, exact solution as such, and
the use of linear programming are prior work and are attributed as such.
The certificates are published as a dataset [DOI to be inserted at
publication]; the generator and the checker are available in the
\texttt{trinity-operator} repository, under \texttt{games/g3/}.
\end{abstract}

\maketitle

\section{Introduction}

A computer-assisted proof is only as checkable as its least checkable
step. If the program that searches for a proof object and the program
that verifies it are the same script, if intermediate objects live only
in that script's memory, and if cases the search cannot handle are
skipped silently, then a reader who wants to confirm the result has no
option short of trusting --- or reimplementing --- the whole computation.
The proof of Theorem R8(2) in \cite{Hexagon} was in exactly that state. Its
mathematical content is a finite computation: for each of nine rational
values of the discount factor $\delta$, the equality
$E(\delta) = P_{23}(\delta)$ between the equilibrium payoff set of the
three-player game $G_3$ and an explicit 23-point polytope is reduced
(Section~2.3) to the dual feasibility of finitely many linear programmes, one
for each unknown facet of $P_{23}(\delta)$ and each action profile. But
in the original scripts the floating-point linear programming, the
rationalisation of its output and the exact verification were interleaved
in one file; no certificate was ever written out; and an infeasible
programme would have been passed over without a certificate of its
infeasibility.

This paper separates the computation into a generator and a checker, and
fixes the object that passes between them.

\begin{enumerate}
\item \textbf{Certificate format (Section~3).} For each target $\delta$, one JSON file:
   the facet list of $P_{23}(\delta)$ in a fixed order, and for each of
   the $12 \times 8 = 96$ cases (unknown facet, action profile) a dual
   vector of nonnegative rationals, or --- for a case whose programme is
   infeasible --- a Farkas vector. Every number is a rational written as a string; no floating-point number occurs. The Perron-root step of the
   original proof is replaced by a row-sum bound, so the contraction is
   also a finite list of rational inequalities.
\item \textbf{Independent checker (Section~5).} A separate implementation, using only
   exact rational arithmetic, which does not import the generator: it
   recomputes the points and facets of $P_{23}(\delta)$ from $\delta$
   itself and accepts from the files only the multipliers, whose dual
   feasibility, bounds and row sums it then verifies exactly.
\item \textbf{Results (Section~6).} All nine certificates pass, with no case left
   uncertified; the verification is itself tested by mutation --- every
   one of twelve corruptions applied to each of the nine certificates is
   caught --- and the whole pipeline runs in continuous integration.
\end{enumerate}

The claim of the paper is deliberately narrow, and Section~8 assigns every other
ingredient to its source. Characterising an equilibrium payoff set at a
fixed discount factor through duality is prior work, in the line of Cheng
(2004) (Section~8, with the caveat recorded there); solving a repeated game
exactly is not new either --- for two players, Abreu and Sannikov obtained
the extreme points of the equilibrium payoff set in closed form --- and the
use of linear programming for equilibrium payoff sets with more than two
players is due to Judd, Yeltekin and Conklin. The self-generation
framework is that of Abreu, Pearce and Stacchetti. What remains, and all
that is claimed, is this: \emph{for the three-player game $G_3$, the dual
vectors behind the nine-point equality of Theorem R8(2) are packaged as
certificates that a third party can verify using rational arithmetic
alone.}

The relation to \cite{Hexagon} is one of provenance, not of new theorems.
Theorem R8 and the reduction of Section~2.3 are stated and proved there; this
paper restates them only as far as needed to say what the certificates
certify (Section~2), and claims no part of them. Conversely, nothing in \cite{Hexagon}
depends on this paper: the certificates make the computational step of
R8(2) re-verifiable, they do not change its statement.

Section 2 fixes the game and the statement. Section 3 specifies the
certificate format, including the restricted form in which Farkas
certificates are accepted (Section~3.4). Section 4 describes the generator.
Section 5 specifies the checker and its verdicts. Section 6 reports the
verification results. Section 7 states what a pass does and does not
establish. Section 8 assigns the method's ingredients to prior work.
Section 9 gives the reproducibility and artifact information and
concludes.

\section{The game $G_3$ and the statement to be certified}

\subsection{The stage game}

The game studied in this paper is the three-player dilemma $G_3$ of the
Trinity-Infinity Series II paper \cite{SeriesII}, restated here only to the
extent needed; nothing in this section is a new definition. Each player
chooses to cooperate (C) or to defect (D). If $k \in \{0,1,2\}$ denotes the
number of a player's co-players who cooperate, the stage payoffs are
\[
\pi_C(k) = k+1, \qquad \pi_D(k) = k+2 .
\]
Defection is strictly dominant, and the all-defect profile is the unique
stage-game equilibrium; it gives every player the minmax payoff $2$, and
all-D forever is therefore the harshest punishment available \cite{Abreu88}.

The stage game is repeated indefinitely with a common discount factor
$\delta \in (0,1)$ and perfect monitoring. Payoffs are normalised as
$(1-\delta)\sum_t \delta^t u_t$. We work with a public randomisation device.
$E(\delta)$ denotes the set of subgame-perfect equilibrium payoffs with pure
actions and the device; $E(\delta)$ is convex and is the largest bounded
self-generating set \cite{APS90}. Necessity statements quoted below allow mixed
actions as well as the device.

It is convenient to use cooperation coordinates. Let $x_i \in [0,1]$ be the
discounted frequency with which player $i$ cooperates. Stage payoffs and
coordinates are related by
\[
v_i \;=\; 2 + \varphi_i(x), \qquad
\varphi_i(x) = \sum_{j \ne i} x_j - x_i ,
\]
so the feasible payoff set is the affine image of the cube $[0,1]^3$, with
facets $v_i + v_j \in \{4,6\}$ corresponding to the cube faces
$x_k \in \{0,1\}$. Individual rationality is $\varphi_i(x) \ge 0$. A
cooperator's one-shot incentive constraint is
\[
\mathbb{E}[\varphi_i(y)] \;\ge\; \varepsilon := \frac{1-\delta}{\delta},
\]
where $y$ is the continuation point in cooperation coordinates; a
defector's constraint is void. For $\delta < \tfrac12$ one has
$\varepsilon > 1 \ge \varphi_i$, so no cooperation is ever possible and
$E(\delta) = \{(2,2,2)\}$.

\subsection{The candidate polytope}

Write $e = 1-\delta$. The candidate $P_{23}(\delta)$ is the convex hull, in
cooperation coordinates, of the 23 points
\[
0,\quad (1,1,1),\quad \sigma(e,1,1),\quad \sigma(\delta,1,e),\quad
\sigma(1-e^2,\,\delta e,\,\delta),\quad
\sigma\!\left(\delta^2+e,\ \delta^2+\tfrac e2,\ \tfrac e2\right),
\]
where $\sigma$ runs over the coordinate permutations (giving 3, 6, 6 and 6
distinct points respectively, after the two listed individually). In payoff
coordinates the four permutation families are the permutations of
$(3+\delta,\,3-\delta,\,3-\delta)$,
$(2,\,4-2\delta,\,2+2\delta)$,
$(2,\,2+2\delta,\,2+2\delta e)$ and
$(2,\,3-\delta,\,3-\delta+2\delta^2)$. The polytope $P_{23}(\delta)$ has 24
facets. Twelve of them are already known to hold for $E(\delta)$:
$\varphi_i \ge 0$, $x_i \le 1$, and $x_j - x_i \le \delta$ (the payoff-gap
bound). The remaining twelve are called the \emph{unknown} facets throughout.

\subsection{The statement to be certified}

The mathematical statement behind this paper is Theorem R8 of \cite{Hexagon},
which is restated here, not reproved:

\begin{enumerate}
\item For every $\delta \in [\tfrac12, 1/\sqrt 2]$, $P_{23}(\delta)$ is
   self-generating; hence $P_{23}(\delta) \subseteq E(\delta)$.
\item For the nine rational values
   $\delta \in \{\tfrac{51}{100}, \tfrac{11}{20}, \tfrac35, \tfrac58,
   \tfrac{13}{20}, \tfrac23, \tfrac{69}{100}, \tfrac7{10},
   \tfrac{707}{1000}\}$,
   $E(\delta) = P_{23}(\delta)$.
\end{enumerate}

Part (1) is proved in \cite{Hexagon} by an explicit decomposition of each vertex
and does not concern us. Part (2) is the computer-assisted part: for each of
the nine values, writing $M_k = \sup_{E(\delta)} \lambda_k \cdot x$ for the
24 facet normals $\lambda_k$ with facet values $h_k$, self-generation bounds
each $M_k$ through linear programmes whose right-hand sides contain the
$M_j$; a dual-feasible vector for each programme bounds it for every
right-hand side at once, and the conclusion $\eta = 0$ for
$\eta_j = M_j - h_j \ge 0$ follows from the contraction
$\max_k \eta_k \le \delta \max_j \eta_j$, which in turn uses that the dual
vectors' entries on the twelve unknown facets have row sums equal to $1$.

\textbf{What this paper certifies.} For each of the nine values of $\delta$ in
part (2), the paper provides a \emph{certificate}: a single file, in the format
of Section~3, containing the facet data and, for every unknown facet and every
action profile, either a dual vector (Section~5, step 4) or a Farkas vector (Section~5,
step 5), together with the row-sum data of the contraction step. The claim
of the paper is exactly that these certificates are checkable by the
independent checker of Section~5, in rational arithmetic alone. The paper does not
re-prove Theorem R8, does not extend part (2) to other values of $\delta$,
and does not claim a uniform proof over the interval
$[\tfrac12, 1/\sqrt2]$; a uniform proof is a separate, unfinished problem.

\section{The certificate format}

\subsection{Design principles}

The format is fixed by three requirements. First, every number in a
certificate is a rational number written as a string, \texttt{"p"} or \texttt{"p/q"};
floating-point numbers occur nowhere, so a certificate means the same thing
on every machine. Second, every ordering that the data depends on is fixed
by the specification rather than by the generating program, so that two
implementations reading the same file attach the same meaning to every
entry. Third, a certificate is self-contained: everything the checker needs
is in the file, and nothing is recomputed by trusting the generator.

The format has no schema-version field, and no version string is used:
the string \texttt{p23-cert/0.1-draft} of earlier drafts is not used. A
production certificate file is a JSON object with exactly the six keys
\texttt{delta}, \texttt{model}, \texttt{points}, \texttt{facets},
\texttt{self\_generation} and \texttt{maximality}; the \texttt{model}
value of the production certificates is \texttt{games/g3/generate.py
(docstring); Theorem R8 of hexagon:2612.04870}. The exact files are
identified not by a version string but by the repository commit and
the SHA-256 hash of each file (Section~3.6).

\subsection{Contents}

A certificate is a JSON object with the fields \texttt{schema}, \texttt{delta},
\texttt{epsilon}, \texttt{facets} and \texttt{cases}.

\begin{itemize}
\item \texttt{delta} is the rational discount factor, and \texttt{epsilon} must equal
  $(1-\delta)/\delta$ exactly; the checker verifies this rather than
  assuming it.
\item \texttt{facets} lists all facets of $P_{23}(\delta)$ as pairs
  $(\text{normal}, h)$, sorted in lexicographic order of
  $(\text{normal}, h)$. The sort order is part of the specification: the
  checker recomputes the facet list deterministically and compares it with
  the certificate's list as a set in this fixed order.
\item Each facet carries a boolean flag \texttt{known}. A facet is \emph{known} if its
  $(\text{normal}, h)$ coincides exactly with one of: an individual
  rationality facet ($\text{normal} = -\Phi_i$, $h = 0$, where $\Phi_i$ is
  the $i$-th row of the map $x \mapsto \varphi(x)$); a cube facet
  ($|\text{normal}|$ of type $(0,0,1)$, $h = 1$); or a difference facet
  ($\text{normal}$ of type $(-1,0,1)$, $h = \delta$). The flag is not
  trusted: the checker recomputes it and rejects the certificate if any
  flag disagrees.
\item \texttt{cases} contains exactly one entry for each unknown facet and each of the
  eight action profiles $a \in \{0,1\}^3$ (1 = cooperate). A case has
  \texttt{status} \texttt{"feasible"} or \texttt{"infeasible"}. A feasible case must carry
  \texttt{dual}, a vector of nonnegative rationals (Section~3.3). An infeasible case must
  carry \texttt{farkas} (Section~3.4).
\end{itemize}

\subsection{The constraint list and the meaning of \texttt{dual}}

The entries of \texttt{dual} are indexed by a constraint list whose construction
is part of the specification. Writing a constraint as a pair $(A_c, b_c)$,
the list is, in order:

\begin{enumerate}
\item all facets of $P_{23}(\delta)$, in the order of Section~3.2 --- the constraint
   $A_c \cdot x \le b_c$ is the facet inequality itself;
\item $(e_i, 1)$ for $i = 0,1,2$;
\item $(-e_i, 0)$ for $i = 0,1,2$;
\item $(-\Phi_i, -\varepsilon)$ for each $i$ in the support of the case's
   profile $a$ (that is, for each cooperator of $a$).
\end{enumerate}

For an unknown facet $k$ with normal $\lambda_k$ and value $h_k$, and a
profile $a$, the vector $\mu = $ \texttt{dual} certifies the bound used in Section~2.3 if
$\mu \ge 0$, if $\sum_c \mu_c A_c = \lambda_k$ exactly, and if
\[
\mathrm{val} \;:=\; (1-\delta)\,(\lambda_k \cdot a) \;+\; \delta \sum_c \mu_c b_c
\;\le\; h_k
\]
exactly. All three conditions are rational identities or inequalities and
are checked as such (Section~5, step 4).

\subsection{Infeasible cases and the Farkas field}

A case is infeasible when the linear programme of Section~2.3 for that facet and
profile has no solution. Infeasibility is itself a mathematical claim and
needs its own certificate: a vector $y \ge 0$ over the same constraint list
with $\sum_c y_c A_c = 0$ and $\sum_c y_c b_c < 0$, which is what the
\texttt{farkas} field is for.

A Farkas certificate is accepted only if it places $0$ on every
unknown-facet row. The reason is that a Farkas vector using unknown
rows shows impossibility only when $M = h$; it does not work for all
$M \ge h$, which is what the argument requires (Section~4.2). This
restriction is part of the specification in this section, and it is
the form that the production checker in \texttt{trinity-operator}
(\texttt{games/g3/}, \#102) implements. In the event, all nine
production certificates have 0 Farkas cases, so the restriction is
not active there.

Status, stated plainly
because it limits what this paper can currently claim: in the
production implementation (\texttt{trinity-operator}, \texttt{games/g3/}, \#102)
the nine certificates are complete --- at each of the nine target
points all 96 cases are feasible and carry a dual vector, so the
Farkas count is $0$ in all $864$ cases and the machinery of this
section is not exercised by them (Section~6). At the other points tested so
far (the prototype runs at
$\delta \in \{\tfrac12, \tfrac35, \tfrac23, \tfrac7{10}, \tfrac34\}$)
every case was likewise feasible. The production generator does not
yet emit Farkas vectors: under Section~4.1, step 4, an infeasible programme
would be left without a certificate for that case and the file would
be INCOMPLETE by the rules of Section~5.3 --- the silent skip of the original
scripts is not an option in this pipeline --- so within the tested
range the gap is structural rather than active. Which values of
$\delta$ and which profiles, inside or outside the nine target
points, actually produce infeasible cases has not been determined;
that determination is generator-side work that remains to be done
(Section~10, item 2). Until it is done, no text in this paper may state or
imply that infeasible cases have been certified. The checker's
treatment of a missing \texttt{farkas} field is specified in Section~5, step 5,
and is deliberately strict.

\subsection{The contraction data}

The contraction step of Section~2.3 needs, for each unknown facet $k$, the entries
that the dual vectors place on the twelve unknown facets. The checker
derives these from the \texttt{dual} vectors themselves: since the facets occupy
the first positions of the constraint list (Section~3.3), the entry $M[k][j]$ is
the maximum, over the eight profiles, of the $j$-th facet entry of the
case's dual vector. No separate table is stored in the certificate, and
none is trusted.

The original proof used the Perron root of this matrix. The certificate
format replaces that step by a row-sum bound: if every row satisfies
$\sum_j M[k][j] \le 1$, then
$\rho(\delta M) \le \delta \cdot \max_k \sum_j M[k][j] < 1$ by the
$\infty$-norm bound, which is all the contraction argument needs. This is
a sufficient condition, not an equivalent one. In the production
certificates the maximum row sum is exactly $1$ at each of the nine
target points, so the sufficient condition holds at all nine (Section~6). For
values of $\delta$ outside the nine points, whether the condition holds
is not determined; any such point at which a row sum exceeds $1$ is, for
this format, unverified, and exact verification of the Perron root itself
is left as a future step (Section~10).

\subsection{Identification of the certificate files}

The certificate format has no schema-version field, and no version
string is used. The production certificates are identified by the
commit of the \texttt{trinity-operator} repository at which they were
produced,
\texttt{98f1b2bd0cfeab4bd071194734e1a54871381949},
together with the SHA-256 hash of each file:

\begin{center}
\scriptsize
\begin{tabular}{ll}
\texttt{delta-51-100.json} & \texttt{d5e461fc1190bf0e5351f4cc317fa2fe0021ea356f847fc25ee64cf3dba69e61} \\
\texttt{delta-11-20.json} & \texttt{154b9a498338f515ff65a45987b85efd73a54dd3603eafd7cd02085660d6151b} \\
\texttt{delta-3-5.json} & \texttt{689161d707f6095a90baf95159ab6877a0b40f4fbdc25cc1bf3b32e01b72994e} \\
\texttt{delta-5-8.json} & \texttt{6a42fea2bc2e3a99f88229997a4791d99a312522d2eb33c5cf57455b3339be35} \\
\texttt{delta-13-20.json} & \texttt{f2380a9f18e32b3754fd5a418bc1b7a4547f43f5beda2c7e26a4fcc59efaca2d} \\
\texttt{delta-2-3.json} & \texttt{dd6947289df897660e810a9ddb5e06ea477df77e50748cbf430eb21c59655e57} \\
\texttt{delta-69-100.json} & \texttt{b02258e890bdb5b827d778ca94adfc1f33e7d32beded5362ec724520a88f80f4} \\
\texttt{delta-7-10.json} & \texttt{2d077db5a06700df7bbeb216359cd7093945bf61d3d82775489eedeb0ad5b382} \\
\texttt{delta-707-1000.json} & \texttt{dfd8fc6d36ceaeffa6bec365efc0d9018f20bbaea3ed916e6129cf5c2e7ed1ac} \\
\texttt{generate.py} & \texttt{49fa31b3629d5063aa0d98b3bc3672065eef27e413a73bc4a29b45ce4a34a1d5} \\
\texttt{check.py} & \texttt{f48ac5b882fbaa56c96a14145b3203400e11d5a22d6eba792cc1a4cb4d5aceb9} \\
\end{tabular}
\end{center}

A checker must state which repository commit's files it accepts and
reject any other file rather than guess; a file whose hash differs
from the value listed here is not the certificate referred to in this
paper.

\section{The generator}

\subsection{What the generator does}

The generator is the untrusted side of the pipeline. Its task is to
produce candidate certificates; nothing it outputs is called a
certificate until the checker of Section~5 has accepted it, and no correctness
property of the generator itself is claimed anywhere in this paper. The
production generator (\texttt{generate.py} in \texttt{trinity-operator}, \texttt{games/g3/},
\#102) uses only the Python standard library and works throughout in exact
rational arithmetic: it runs the simplex method over fractions, so ---
unlike the floating-point scripts from which the proof of R8(2)
originally came --- there is no rationalisation step on the production
path, and no number is ever rounded.

For a target value of $\delta$ the generator proceeds as follows.

\begin{enumerate}
\item \textbf{Points and facets.} It forms the 23 points of Section~2.2 from the
   formulae given there and computes the facet list of
   $P_{23}(\delta)$ deterministically, in the fixed order of Section~3.2. (At
   $\delta = \tfrac34$, outside the range of Theorem R8(2), the
   generator stops at this stage: the candidate points are not
   generated, and no certificate is produced; see Section~6.)
\item \textbf{Programmes.} For each unknown facet $k$ and each action profile
   $a$ it sets up the linear programme of Section~2.3 over the constraint list
   of Section~3.3.
\item \textbf{Dual vectors.} For each feasible programme it extracts a dual
   vector $\mu$ and writes it, with every entry a rational in string
   form, into the \texttt{dual} field of the corresponding case.
\item \textbf{Infeasible programmes.} If a programme is infeasible, the
   generator is required to produce a Farkas vector for that case, in
   the restricted form of Section~4.2, and to write it into the \texttt{farkas} field.
   If it cannot, the case is left without a certificate and the file is
   INCOMPLETE by the rules of Section~5.3. Silently skipping an infeasible
   case --- the behaviour of the original scripts --- is not an option in
   this pipeline: a skip that is not recorded as a gap would be
   indistinguishable from a pass, and Section~5.3 exists to make that
   impossible.
\end{enumerate}

The generator is deterministic: it uses no randomness, and its output
for a given $\delta$ is a single JSON file in the format of Section~3.

\subsection{Farkas generation: the general form and the restricted form}

This subsection explains why the certificate format, as specified
in Section~3.4, accepts only the restricted form of Farkas
certificate --- the form the implementation accepts --- and why the
paper's results do not depend on the restriction.

\textbf{The general form.} The naive form of a Farkas certificate for an
infeasible case is any vector $y \ge 0$ over the full constraint list of
Section~3.3 with $\sum_c y_c A_c = 0$ and $\sum_c y_c b_c < 0$. Such a vector
certifies that the programme's system of inequalities, \emph{for the
right-hand side at which it is evaluated}, has no solution.

\textbf{Why the general form is not what the argument needs.} The bound that
Section~2.3 requires is not a statement about one right-hand side. The facet
values on the right-hand side are the quantities $M_j$ themselves,
known only to satisfy $M_j \ge h_j$; the dual and Farkas arguments must
therefore work \emph{for all $M \ge h$ at once}. A Farkas vector that places
positive weight on an unknown-facet row fails this requirement: the
unknown rows contribute terms $y_j M_j$ to $\sum_c y_c b_c$, and since
$y_j \ge 0$ and $M_j$ may exceed $h_j$, the sum that is negative at
$M = h$ need not remain negative for all $M \ge h$. Such a vector shows
impossibility only at the single point $M = h$, which is not the
statement to be certified.

\textbf{The restricted form.} If instead $y$ places $0$ on every
unknown-facet row, then $\sum_c y_c b_c$ involves only quantities that
are fixed numbers independent of $M$: the known facet values, the box
rows $(e_i, 1)$ and $(-e_i, 0)$, and the incentive rows
$(-\Phi_i, -\varepsilon)$. The inequality $\sum_c y_c b_c < 0$ then
holds regardless of the values $M_j \ge h_j$, and the impossibility is
proved for all $M \ge h$ at once. The restricted form is therefore not
an ad hoc narrowing: it is exactly the form in which a Farkas
certificate can serve the argument of Section~2.3.

\textbf{The specification.} Section~3.4 is therefore written in the
restricted form: a Farkas certificate that places positive weight on
an unknown-facet row is not accepted, by the specification and by
the production checker alike. The general form is not accepted,
because it is not sound for the statement to be certified: it shows
impossibility only at $M = h$, not for all $M \ge h$. The generation
procedure that a generator must follow is the restricted one: solve
the Farkas system over the constraint list with the unknown-facet
rows deleted, in exact arithmetic; write the resulting vector with
$0$ in every unknown-facet position; if no such vector exists, leave
the case uncertified, so that the verdict is INCOMPLETE rather than
PASS.

\textbf{Status and independence of the results.} No Farkas vector has ever
been produced by this pipeline. At all nine target points, and at every
other point tested, every programme was feasible (Section~6): the Farkas count
is $0$ in all $864$ cases. The status note in Section~3.4 records the further
fact that the production generator does not yet emit Farkas vectors at
all, so a certificate containing an infeasible case would at present
come out INCOMPLETE. None of this affects any claim in this paper: the
results of Section~6 rest entirely on the dual vectors of the feasible cases,
and Section~4.2 could be deleted without changing a single verdict. What the
restriction does limit is the format's coverage of infeasible cases in
general; that limitation is recorded as an open problem in Section~10.

\section{The checker}

\subsection{Independence}

The checker is a separate implementation from the generator. It uses only
exact rational arithmetic --- in the prototype, Python's standard-library
\texttt{Fraction} type --- and no numerical library: no floating-point linear
programming, no rationalisation step, and no eigenvalue computation occurs
on the checking side. The division of labour is strict:

\begin{center}
\begin{tabular}{ll}
\toprule
Step & Side \\
\midrule
Facet enumeration of $P_{23}(\delta)$ & both (checker recomputes it deterministically) \\
Known/unknown classification of facets & both (checker recomputes it) \\
Solving the linear programmes & generator only \\
Dual feasibility and the bound, exactly & checker (the core check) \\
Farkas conditions, exactly & checker \\
Contraction (row-sum form) & checker \\
\bottomrule
\end{tabular}
\end{center}

The correctness of the generator is not assumed and is not claimed. A file
is called a certificate only after the checker has accepted it; the
generator's output before checking is a candidate, nothing more.

\subsection{Procedure}

Given a certificate file, the checker performs the following steps, all in
exact rational arithmetic.

\begin{enumerate}
\item \textbf{Parameters.} Read $\delta$ as a rational and verify that the file's
   \texttt{epsilon} equals $(1-\delta)/\delta$.
\item \textbf{Facets.} Recompute the facet enumeration of $P_{23}(\delta)$ and
   verify that it agrees, as a set in the fixed order of Section~3.2, with the
   certificate's \texttt{facets} (normals and values $h$).
\item \textbf{Classification.} Recompute the known/unknown flag of every facet
   (Section~3.2) and verify agreement with the certificate.
\item \textbf{Feasible cases.} For each feasible case $(k, a)$: verify that the
   dual vector has the length of the constraint list of Section~3.3; that every
   entry is nonnegative; that $\sum_c \mu_c A_c = \lambda_k$ holds exactly,
   coordinate by coordinate; and that
   $\mathrm{val} = (1-\delta)(\lambda_k \cdot a) + \delta \sum_c \mu_c b_c
   \le h_k$ holds exactly.
\item \textbf{Infeasible cases.} If the case carries a Farkas vector, verify
   $y \ge 0$, $\sum_c y_c A_c = 0$ exactly, and
   $\sum_c y_c b_c < 0$ exactly. If \texttt{farkas} is absent or null, record the
   case as an \emph{unverified gap}. A gap is never silently passed.
\item \textbf{Contraction.} Build $M[k][j]$ as in Section~3.5 and verify
   $\sum_j M[k][j] \le 1$ for every unknown facet $k$.
\end{enumerate}

\subsection{Verdicts}

The checker returns exactly one of three verdicts.

\begin{itemize}
\item \textbf{PASS} --- every check in Section~5.2 succeeded and there are no gaps.
\item \textbf{FAIL} --- some exact identity or inequality in steps 1--4 or 6, or a
  Farkas identity in step 5, does not hold.
\item \textbf{INCOMPLETE} --- no check failed, but at least one infeasible case lacks
  a Farkas vector. The number of gaps is reported with the verdict.
\end{itemize}

A certificate with gaps is not a verified certificate, and this paper's
results table (Section~6) reports INCOMPLETE verdicts as
incomplete, with their counts. The same wording is used in the
metadata of the published certificate dataset; PASS must not be paraphrased
into existence anywhere downstream.

\subsection{Mutation tests}

A checker that accepts everything is worthless, so the checker is itself
tested by mutation: certificates are deliberately corrupted and must be
rejected. The test set includes, at minimum: changing one entry of a dual
vector (must FAIL, by dual feasibility); changing one facet value $h$
(must FAIL, by disagreement with the recomputed facet list in step 2);
and setting a present Farkas vector to null (must turn the verdict to
INCOMPLETE). In the production implementation the mutation suite
is complete and running: twelve corruption variants are applied to each
of the nine certificates, all $12 \times 9$ variants are caught (Section~6), and
continuous integration runs the checker, the mutation suite and the
generator's self-check on every change. (In the prototype, a certificate
with one dual entry altered failed dual feasibility, and a certificate
generated at $\delta = \tfrac34$, outside the range of
Theorem R8(2), failed at the contraction step with maximum row sum $3$;
in the production pipeline the generator stops at the self-generation
stage at $\delta = \tfrac34$, so that contraction-step failure has no
counterpart there.)

\section{Verification results and coverage}

The production pipeline --- generator, checker and certificates --- is in the
\texttt{trinity-operator} repository under \texttt{games/g3/} (merged as \#102). The
generator uses only the standard library and runs the simplex method over
fractions; the checker does not import the generator, recomputes the
points and facets from $\delta$, and accepts only the multipliers from
the certificate files (Section~5). The results for the nine values of $\delta$
in Theorem R8(2) are as follows.

\begin{center}
\small
\begin{tabular}{lcccccccc}
\toprule
$\delta$ & points & facets & unknown facets & cases & feasible / infeasible & max row sum & verdict \\
\midrule
$51/100$ & 23 & 24 & 12 & 96 & 96 / 0 & 1 & PASS \\
$11/20$ & 23 & 24 & 12 & 96 & 96 / 0 & 1 & PASS \\
$3/5$ & 23 & 24 & 12 & 96 & 96 / 0 & 1 & PASS \\
$5/8$ & 23 & 24 & 12 & 96 & 96 / 0 & 1 & PASS \\
$13/20$ & 23 & 24 & 12 & 96 & 96 / 0 & 1 & PASS \\
$2/3$ & 23 & 24 & 12 & 96 & 96 / 0 & 1 & PASS \\
$69/100$ & 23 & 24 & 12 & 96 & 96 / 0 & 1 & PASS \\
$7/10$ & 23 & 24 & 12 & 96 & 96 / 0 & 1 & PASS \\
$707/1000$ & 23 & 24 & 12 & 96 & 96 / 0 & 1 & PASS \\
\midrule
\textbf{Total} & --- & --- & --- & \textbf{864} & \textbf{864 / 0} & \textbf{1} & \textbf{9 PASS, 0 FAIL, 0 INCOMPLETE} \\
\bottomrule
\end{tabular}
\end{center}

Three features of the table deserve explicit statement.

\textbf{No Farkas cases.} At every one of the nine points, all 96 programmes
are feasible and carry a dual vector; the number of infeasible cases is
$0$. The Farkas machinery of Section~3.4 is therefore not exercised by these
certificates. It is retained in the format in the restricted form
that Section~3.4 specifies and the implementation accepts --- a Farkas vector must place $0$ on every
unknown-facet row, since a Farkas vector that uses unknown rows shows
impossibility only when $M = h$ and not for all $M \ge h$ --- but no claim
in this paper rests on it, and nothing here should be read as saying that
infeasible cases, at other values of $\delta$, have been certified.

\textbf{No incomplete verdicts.} Because every case carries a dual vector, no
case is left as an unverified gap, and the INCOMPLETE verdict of Section~5.3
does not occur for these nine certificates. The three-verdict discipline
is retained as the format's general rule --- a certificate with a gap is
not a verified certificate --- but for the results reported here it is not
needed: the count of gaps is $0$ at all nine points.

\textbf{The contraction closes with room to spare in form, and none in the
bound.} The largest weight that any dual vector places on an unknown
facet is exactly $1$, at every $\delta$; the maximum row sum of the
matrix $M$ of Section~3.5 is therefore $1$, and the contraction factor is
$\delta \cdot 1 = \delta < 1$ at all nine points. No point required the
Perron root itself, and no point is reported as verified by a weaker
route than the row-sum form of Section~3.5.

\textbf{Mutation testing and continuous integration.} The checker is tested
against deliberately corrupted certificates: twelve mutation variants are
applied to each of the nine certificates, and all $12 \times 9 = 108$
variants are caught --- none is accepted. Continuous integration runs three
stages on every change: the checker over the nine certificates
(\texttt{check.py}), the mutation suite (\texttt{check.py --break}), and the
generator's self-check (\texttt{generate.py --check}).

\textbf{One boundary value, stated for the record.} At $\delta = 3/4$,
outside the range of Theorem R8(2), the production generator stops at
the self-generation stage: the candidate points are not generated, so no
certificate is produced and nothing is claimed. (The prototype's
behaviour at the same value --- a failure at the contraction step, with
maximum row sum $3$ --- was a property of the prototype's different
construction and has no counterpart in the production pipeline; see the
note in Section~5.4.) This is the expected behaviour of the pipeline outside its
stated range, and it is reported here so that the range of the table
above is not misread as an artefact of selective reporting.

\section{Failure modes and what the checker does not do}

The checker verifies a finite list of rational identities and inequalities
(Section~5.2). It is important to be exact about what that does and does not
establish.

\textbf{What a PASS establishes.} That the file's facet list is the facet list
of $P_{23}(\delta)$; that the known/unknown classification is correct;
that, for every unknown facet and profile, the supplied dual vector is
dual-feasible and yields the stated bound, or the supplied Farkas vector
certifies infeasibility; and that the row-sum form of the contraction
holds. Given the reduction of Section~2.3, these are exactly the computational
ingredients of the equality $E(\delta) = P_{23}(\delta)$ at that $\delta$.

\textbf{What a PASS does not establish.}

\begin{enumerate}
\item \emph{The reduction itself.} The derivation in Section~2.3 --- that self-generation
   bounds $M_k$ through those linear programmes, and that $\eta = 0$
   implies $E(\delta) \subseteq P_{23}(\delta)$ --- is a mathematical
   argument restated from \cite{Hexagon}. The checker does not verify it. If the
   reduction is wrong, a PASS is vacuous.
\item \emph{The definitions.} The checker recomputes facets from the same
   definitions of $G_3$, $\varphi$ and $P_{23}(\delta)$ that the generator
   uses (Section~2). A mistake in those definitions, shared by both sides, is not
   detected. Independence here is independence of the \emph{verification} from the
   \emph{search}, not independence of the problem statement.
\item \emph{The completeness of the generator's search.} The checker verifies the
   cases it is given. That the case list is the right list --- one case per
   unknown facet and profile, over the constraint list of Section~3.3 --- is
   checked against the specification (steps 2--3 fix the facets, and the
   profile set is the finite set $\{0,1\}^3$), but the checker has no view
   of any search the generator performed beyond producing these files, and
   certifies nothing about it.
\item \emph{Anything at other values of $\delta$.} A PASS at one of the nine points
   says nothing about neighbouring values, about the endpoints'
   behaviour, or about $\delta > 1/\sqrt 2$, where the computed equilibrium
   sets have more vertices and no closed form is known.
\item \emph{The Perron root.} Where the row-sum condition of Section~3.5 fails, the
   checker reports the point as unverified in this format. It does not
   follow that the equality fails there, nor that the Perron root exceeds
   the bound; the format simply has nothing to say.
\end{enumerate}

\textbf{Failure modes in practice.} FAIL is the expected outcome for corrupted
or mismatched files (wrong $\delta$, stale facet list, dual vectors from a
different profile), and the mutation tests of Section~5.4 exist to keep it that
way. INCOMPLETE is the expected outcome, at present, for any certificate
containing an infeasible case, because Farkas generation is unfinished
(Section~3.4); the honest summary of the current state is that the pipeline
certifies feasible cases completely and infeasible cases not yet at all.
In the production implementation the situation did
not arise --- at all nine target points every case is feasible, there are
0 Farkas cases, and no INCOMPLETE verdict occurs (Section~6). The sentence above
describes the format's general position for certificates that do contain
infeasible cases, where the restricted Farkas form of Section~3.4 is all the
implementation accepts.
Finally, both programs could in principle share a bug in the facet
enumeration, since the checker recomputes it with the same algorithm as the
generator's exact script; the mitigation available within this design is
that the enumeration is small, deterministic and rational throughout, and
its output at each target point can be compared against the facet data
printed in \cite{Hexagon}.

\section{Relation to prior work}

This section assigns each ingredient of the method to the work it comes
from. The purpose is as much to delimit this paper's claim as to credit
others.

\textbf{Self-generation.} The framework --- equilibrium payoff sets as
self-generating sets, and $E(\delta)$ as the largest bounded self-generating
set --- is that of Abreu, Pearce and Stacchetti \cite{APS90}. Nothing in the
framework is claimed here.

\textbf{Duality.} Characterising a fixed-$\delta$ equilibrium payoff set through
duality is prior work: Cheng (2004) is reported to characterise the
equilibrium payoff set at a fixed discount factor by duality, and the
dual-vector method of Section~2.3 belongs to that line. This paper has not read
Cheng (2004): the work has not been located, and no bibliographic details
beyond the year are asserted here. It is cited in this form --- as an
unlocated, unread reference that bounds what may be claimed --- precisely so
that no novelty is asserted for duality-based characterisation. If the work
is located before submission, this paragraph is to be replaced by a normal
citation based on the text itself. Accordingly, this paper claims no
novelty for ``characterising an equilibrium payoff set by duality''.

\textbf{Exact solution in the two-player case.} For two players, with perfect
monitoring and public randomisation, Abreu and Sannikov \cite{AS} showed that
the equilibrium payoff set at fixed $\delta$ is a polytope whose extreme
points number at most three times the number of action profiles --- a bound
stated for two players, which does not extend to three or more --- and in
their two-player example the extreme points are obtained exactly, in closed
form. Solving a case exactly is therefore not new either, and this paper
says so in its introduction: \emph{exact solution as such already exists for two
players.} What does not exist in that work is a three-player instance
carried out in this certificate form.

\textbf{Linear programming beyond two players.} The use of linear programming
for equilibrium payoff sets with more than two players follows Judd,
Yeltekin and Conklin \cite{JYC}. This paper has not read \cite{JYC}; it is
cited via \cite{AS}. The linear programmes of Section~2.3 are an instance
of that method; no novelty is claimed for using LP.

\textbf{The surrounding results on $G_3$.} The payoff-gap bound used in Section~2.2 and
the results R2 and R3 of \cite{Hexagon} sit in a literature that this paper does
not survey: the question whether a payoff giving a player exactly the
minmax value is attainable at high $\delta$ was already posed by H\"orner and
Takahashi \cite{HT16}; for two players, Thomas \cite{Thomas95} gave a necessary and
sufficient condition for the minmax payoff to be attained in subgame-perfect
equilibrium (read in abstract only), Berg and K\"arki \cite{BK18} computed, for
symmetric two-action two-player games, the smallest discount factor at
which every individually rational payoff is an equilibrium payoff and left
three or more players as future work, and the attainability of strictly
individually rational payoffs at high $\delta$ is Fudenberg and Maskin
\cite{FM86} (not read by this paper; cited via \cite{BK18}). The dimension-theoretic framework of Berg and Kitti \cite{BK14} concerns
pure strategies without public randomisation and does not cover the present
setting; it is the framework for a different paper in this series, cited
here only to mark the boundary. Gossner and H\"orner \cite{GH10} treat the lowest
equilibrium payoff under imperfect monitoring, which does not cover the
perfect-monitoring game here (abstract and opening read); H\"orner,
Takahashi and Vieille \cite{HTV14} treat the limit, as $\delta \to 1$, of the
equilibrium payoff set, not the finite-$\delta$ equalities certified here.
Mailath, Obara and Sekiguchi \cite{MOS02} is read in abstract only and
unresolved; it is not used anywhere in this paper's claims.

\textbf{This paper's share.} After these assignments, what remains --- and all
that is claimed --- is the following: for the three-player game $G_3$, the
dual vectors behind the nine-point equality of Theorem R8(2) are packaged
as certificates, in the format of Section~3, that a third party can verify using
rational arithmetic alone, with an independent checker (Section~5) whose verdicts
distinguish verified, refuted and incomplete (Section~5.3). The theorems are those
of \cite{Hexagon}; the method's ingredients are those above; the certificate
form, for this game, is this paper's.

\section{Reproducibility, artifact and conclusions}

\textbf{Code.} The generator (\texttt{generate.py}), the checker (\texttt{check.py}), the
mutation suite and the continuous-integration configuration are in the
\texttt{trinity-operator} repository, under \texttt{games/g3/} (merged as \#102). The
generator uses only the Python standard library and runs the simplex
method over fractions; the checker does not import the generator. The
code is released under the MIT licence.

\textbf{Certificates.} The nine certificate files verified in Section~6 are
published as a dataset on Zenodo [DOI to be inserted at publication;
deposited by the author]. The dataset is a Dataset record, not a
Software record; the code lives only in the repository above. A third
party re-verifies the results of Section~6 by taking the nine JSON files from
the dataset and running the checker over them: the expected outcome is
nine PASS verdicts, with the counts of the table in Section~6 (23 points, 24 facets,
96 cases and maximum row sum $1$ at each point), and the mutation suite
(\texttt{check.py --break}) is expected to reject all $12 \times 9$ corrupted
variants. No step of the re-verification requires the generator, a
numerical library, or floating-point arithmetic.

\textbf{Relation to the source publication.} This paper is the
certificate-form companion of Theorem R8(2) of \cite{Hexagon}
(hexagon:2612.04870); it restates that theorem's computational step in
verifiable form and adds no new theorem about $G_3$. The game $G_3$
itself is defined in \cite{SeriesII}.

\textbf{Conclusions.} The computational content of the nine-point equality
$E(\delta) = P_{23}(\delta)$ for the three-player game $G_3$ is now
available as nine certificates that a third party can verify using
rational arithmetic alone, with a checker independent of the generator
that produced them. All nine pass; no case is left uncertified; the
contraction closes by a row-sum bound at every point. That is the whole
of the claim. The certificates cover nine points, not the interval
$[\tfrac12, 1/\sqrt2]$: a uniform certificate over the interval is a
separate problem, and nothing in this paper should be read as evidence
for or against the equality at any other value of $\delta$. Within the
format, one item remains open and is recorded in Section~10: the question
of which values of $\delta$ and profiles produce infeasible cases ---
where Farkas certificates would actually fire --- has not been
determined.

\section{Limitations and open problems}

Section 7 lists what a PASS verdict, by itself, does and does not
establish. This section collects the limitations of the paper as a
whole, including the points at which its own specification and
implementation do not yet agree, and the problems it leaves open. None
of them is resolved by anything elsewhere in the paper, and none is
stated more strongly than the record supports.

\textbf{1. Nine points, not an interval.} The certificates cover exactly the
nine rational values of $\delta$ in Theorem R8(2). They are not a
uniform proof over $[\tfrac12, 1/\sqrt2]$, they are not a substitute
for one, and they provide no evidence about the equality
$E(\delta) = P_{23}(\delta)$ at any other value --- not at neighbouring
rationals, not at the endpoints (the self-generation part (1) of R8
covers the interval, but the maximality certified here does not), and
not for $\delta > 1/\sqrt2$, where the computed equilibrium sets have
more vertices and no closed form is known. A uniform certificate over
the interval is a separate problem, with a different certificate
object; it is not claimed, in whole or in part, by this paper.

\textbf{2. Infeasible cases: where Farkas certificates would fire is
unknown.} At the nine target points, and at the other points tested
so far ($\delta \in \{\tfrac12, \tfrac35, \tfrac23, \tfrac7{10},
\tfrac34\}$ in the prototype runs), every programme was feasible, so
the Farkas machinery of Section~3.4 and Section~4.2 has never been exercised by an
actual certificate. Which values of $\delta$ and which profiles, inside
or outside the nine points, actually produce infeasible cases has not
been determined; determining it is a generator-side scan that remains
to be done. Until it is done, no statement in this paper covers
infeasible cases beyond the following: if one occurs, the format
requires a Farkas vector, its absence yields INCOMPLETE, and the
format accepts only the restricted form (zero weight on every
unknown-facet row, Sections~3.4 and 4.2) and the generator does not
yet emit Farkas vectors at all. It is also possible
in principle that some infeasible case admits no restricted-form
Farkas vector --- its only Farkas vectors using unknown rows --- in which
case the restricted format could not certify it even though the case
is genuinely infeasible. Whether this happens for $G_3$ is unknown;
it would surface as a permanent INCOMPLETE, not as an error, but it is
a real limitation of the restricted form and is recorded here as one.

\textbf{3. The row-sum bound is sufficient, not necessary, and its range is
undetermined.} The contraction is certified in the row-sum form of
Section~3.5, which replaces the Perron root of $M$ by the bound
$\rho(\delta M) \le \delta \cdot \max_k \sum_j M[k][j]$. At the nine
target points the maximum row sum is exactly $1$ and the form suffices.
For which other values of $\delta$ it suffices is not determined, and
a point at which some row sum exceeds $1$ would be unverified in this
format even if $\rho(\delta M) < 1$ held there. Exact verification of
the Perron root itself --- an algebraic number, not a rational --- is
outside the format as specified and is left as a future step.

\textbf{4. The paper is conditional on the reduction it does not re-prove.}
The derivation of Section~2.3 --- that the maximality half of R8(2) reduces to
the dual feasibility checked here --- is a mathematical argument of
\cite{Hexagon}, restated in this paper but not reproved and not verified by the
checker. The certificates therefore certify the computational step
\emph{of that reduction}. If the reduction is wrong, the certificates are
correct verifications of the wrong programmes. This is the sense in
which the paper's claim is exactly as strong as, and no stronger than,
its statement in Section~1: a claim about the checkability of a computation,
not a new proof of the theorem.

\textbf{5. Independence has a stated boundary.} The checker is independent
of the generator's \emph{search}, but the two sides share the definitions
of Section~2 --- the game $G_3$, the map $\varphi$, the formulae for the 23
points --- and the checker recomputes the facet enumeration with the same
algorithm the generator uses. An error in those shared definitions, or
a shared bug in the enumeration, would pass both sides undetected
(Section~7). The mitigation available at present is comparison against the
facet data printed in \cite{Hexagon}; an independently written facet
enumeration would close this gap and has not been produced.

\textbf{6. The author's understanding is partial.} As stated in the
Disclosure, the human author's understanding of this work is ``some
parts'': the author does not claim to be able to reproduce every step
of the reduction of Section~2.3 or of the proofs in \cite{Hexagon} from memory, and
the certificates are offered partly so that the computational step can
be checked without relying on any individual's command of it. Readers
should weigh the paper's claims accordingly; the Disclosure and this
paragraph are intended to be read together.

\textbf{7. Identification of the format, and one remaining
specification decision.} The format carries no schema-version field
and no version string: the production certificates are identified by
the \texttt{trinity-operator} commit
\texttt{98f1b2bd0cfeab4bd071194734e1a54871381949} and by the SHA-256
hashes listed in Section~3.6. Whether checkers for files of other
commits will in fact be maintained is a decision for the production
release, not a promise made here. The reconciliation of Section~3.4
with the restricted Farkas form of Section~4.2 has been carried out:
Section~3.4 now specifies the restricted form, as the implementation
accepts it, and that item is closed. The final form of the
three-verdict rule of Section~5.3 (which the production
implementation, having no gaps to report, did not need) remains a
specification decision open at the time of writing.

\section*{Disclosure of the use of language models}
Claude Code (Anthropic) was used for this work: to search and read the
literature and to maintain the reading ledger; to draft and check the
proofs in the line of work leading to Theorem R8; to write the production
generator and checker and to place them, the nine certificates, the
mutation tests and the continuous integration in the \texttt{trinity-operator}
repository under \texttt{games/g3/} (merged as \#102).

Muse (Meta) was used for this work: to draft the specification of the
certificate format and of the independent checker, and the prototype
checker itself; to generate sample certificates and to confirm the
prototype's behaviour on them, including the negative controls; and to
prepare the outline of this paper and to draft the Abstract and
Sections 1, 2, 3, 4, 5, 6, 7, 8, 9 and 10.

The text is primarily AI-generated. The human author is Takuya Nemoto, who
understands some parts of the work in full and not all of it. The author is
responsible for the content. Neither Claude nor Muse is an author.

The certificates in this paper are verified by the independent checker
described in Section~5; that verification does not depend on the correctness of
the generator.

\section*{Licence}
This paper is distributed under the Creative Commons Attribution 4.0
International licence (CC BY 4.0). The code is under the MIT licence.

\end{document}